\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\OA}{OA}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\hypersetup{
  pdfauthor={Junho Yeo},
  pdftitle={Fixed Secret Sizes in Entropy-Optimal Secret Sharing on Substituted Trees},
  pdfsubject={Mathematics preprint},
  pdfkeywords={entropy, graph access structures, secret sharing, block length, orthogonal arrays}
}

\begin{document}
\title[Fixed secret sizes on substituted trees]{Fixed Secret Sizes in Entropy-Optimal Secret Sharing on Substituted Trees}
\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{December 22, 2026 (v1.0)}
\begin{abstract}
We determine which prime-power secret sizes attain the optimal ratio of largest share entropy to secret entropy on graphs built by simultaneous tree substitution. Replace the vertices of a $c$-vertex tree by modules, join adjacent modules completely, and add one vertex adjacent exactly to each module. The ratio $2-1/c$ is optimal precisely when every module is complete multipartite. In that case a prime-power size $q$ attains this ratio exactly when it is a $c$th power greater than the largest module part count. At fixed sizes excluded by these conditions, the ratio has an explicit positive gap, independent of the share alphabet sizes. For these substitutions and arbitrary integer $q$, equality of the fixed-size infimum with the unrestricted optimum implies finite attainment. We also obtain an explicit gap from nonexistence of a local orthogonal array, which rules out some composite sizes that satisfy both the power and part-count conditions. Two ten-vertex examples with the same labeled degrees, maximum clique size, and unrestricted optimum have shortest optimal fair-bit blocks of lengths two and four.
\end{abstract}
\maketitle

\section{Model and statements}
Two graph access structures can have the same labeled degrees, maximum clique size, and unrestricted optimal entropy ratio, yet require different block lengths to attain that ratio (Example~\ref{ex:matched}). For ordinary trees, Csirmaz and Tardos~\cite{ct} determined the unrestricted ratio from the largest core; the author's earlier work~\cite{forest} characterizes the attaining secret sizes on forests. Here we determine how replacing vertices by modules changes the necessary secret length. The tree controls its divisibility and the module part count controls a second threshold. For composite sizes we find a further restriction from finite designs.

For a finite graph $G$ with an edge, a perfect law is a tuple of finite random variables $S,(X_v)_{v\in V(G)}$, with $H(S)>0$, such that every edge determines $S$ and every independent set has a joint law independent of $S$. Write $\rho=\max_v H(X_v)/H(S)$, $\sigma(G)=\inf\rho$, and $\sigma_q(G)=\inf_{|\supp S|=q}\rho$ for $q\ge2$. Logarithms are natural. We may make $S$ uniform at fixed $q$: this preserves the conditional law of the shares given $S$, all private marginals, and recovery; it can only decrease $\rho$.

Let $T$ be a tree on $c\ge1$ vertices. Replace each vertex $i$ by a nonempty graph $H_i$, join adjacent modules completely, and attach a witness $y_i$ adjacent to all of $H_i$ and to no other vertex. Witnesses are mutually nonadjacent. Put $\alpha=2-1/c$. When all modules are complete multipartite, let $k$ be the largest number of parts in a module.

\begin{theorem}[Optimal sizes for substitutions]\label{thm:classification}
The unrestricted optimum is $\alpha$ if and only if every module is complete multipartite. If any module is not, then $\sigma(G)\ge 2-1/(c+1)$.

Suppose all modules are complete multipartite and let $q\ge2$.
\begin{enumerate}
\item $\sigma_q(G)=\alpha$ if and only if a finite law with secret support $q$ attains $\alpha$.
\item If $q$ is a prime power, equality holds if and only if $q=t^c$ for an integer $t\ge2$ and $q>k$. For general $q$, both conditions remain necessary. In particular,
\[
 \sigma_q(G)-\alpha\ge
 \frac{\max\{0,\ln(k/q+q^{-\alpha})\}}{c\ln q}.
\]
\item If no index-one $\OA(q^2,k+1,q,2)$ exists, then
\[
 \sigma_q(G)-\alpha\ge
 \frac{\ln(1+1/q)}{(q+1)kc\ln q}.
\]
Here the array has $q^2$ rows and $k+1$ columns over $q$ symbols, with each ordered pair occurring once in any two columns.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:length}
Suppose all modules are complete multipartite. For independent fair bits, $n$ is an optimal length precisely when $c\mid n$ and $2^n>k$. The first such length is $c\lceil\log_2(k+1)/c\rceil$.
More generally, for independent uniform symbols on $r=p^a$ letters ($p$ prime), the optimal lengths are those with $c\mid an$ and $r^n>k$.
\end{corollary}

\begin{example}[Equal degrees, different lengths]\label{ex:matched}
Start with a complete multipartite graph on eight vertices whose parts are four singletons and two doubletons. Regard the singletons as one module and the doubletons as the other, then attach the two witnesses. Exchange two singleton parts for one doubleton across the two modules to obtain the second graph. Both modules still have four vertices, and each ordinary vertex is adjacent to exactly one witness, so every labeled degree is unchanged. In both graphs the clique number is six: a witness-free clique can choose one vertex from each original part; a clique containing a witness has size at most five. Both graphs have optimum $3/2$, but the maximum part count is four in the first and three in the second. Their first optimal fair-bit lengths are therefore four and two, respectively. By Theorem~\ref{thm:classification}, the first graph has $\sigma_4\ge 3/2+\ln(9/8)/(2\ln 4)$.
\end{example}

\section{Proof of the classification}
We use the witnessed-tree results of~\cite{forest}: the core sum bound and its equality case (Theorem~2.1), singleton contraction (Lemma~4.1), and marginal trimming (Theorem~4.2). A transversal of the modules, together with all witnesses, induces the base tree with one pendant leaf per vertex. Thus the core sum bound gives $\rho\ge\alpha$, with no assumption on the internal module graphs.

Fix the uniformized law, put $d=\ln q$ and $\varepsilon=\rho-\alpha\ge0$, and let $Y_i=X_{y_i}$ and $W_i=(Y_j:j\ne i)$. For each $x\in H_i$ choose $x$ in its module's transversal. Singleton contraction charges the conditional singleton excess to the core sum excess, at most $c\varepsilon d$. Consequently
\begin{equation}\label{eq:contraction}
 d\le H(X_x\mid W_i)\le (1+c\varepsilon)d.
\end{equation}
By transversal restriction, the arithmetic gap of~\cite[Theorem~5.1]{forest} also applies: if $q$ is not a $c$th power, then
\[
 \sigma_q(G)\ge\alpha+\frac{1}{72c^3(q+1)q^{1/c}\ln q}.
\]
In particular the power constraint holds for the infimum, without assuming attainment.

\subsection{Internal structure and part count}
If some $H_i$ is not complete multipartite, it has an edge $xb$ and a vertex $w$ adjacent to neither endpoint. Put $W=W_i$, $U=Y_i$, $A=X_x$, $B=X_b$, and $V=X_w$. Privacy of $(W,B,V)$ and recovery at $xb$ imply $H(A\mid W,V)\ge d$. Therefore $I(A;V\mid W)\le c\varepsilon d$ by~\eqref{eq:contraction}. The two-leaf conditional star bound gives
\[
 H(U\mid W)+I(A;V\mid W)\ge2d.
\]
For completeness, subtracting $2d$ expands the left side as
$I(U;A\mid W)+I(U;V\mid W)+I(A;V\mid S,U,W)+H(U\mid S,A,V,W)$.
The identity uses privacy of $(W,U)$ and $(W,A,V)$ and recovery from each pair $(U,A),(U,V)$. Using $H(U\mid W)\le\rho d$ yields $(c+1)\rho\ge2c+1$.

For a module with $k$ parts, choose one representative per part and include its witness, giving a clique of size $k+1$. First draw $W=W_i$, then independently sample two full share tuples at the same $W$ under two distinct secrets. They cannot agree on two clique columns. For each clique share $V$, privacy of $(W,V)$ means the conditional agreement probability is $\sum_v p_V(v\mid W)^2$. Its average is at least $\exp(-H(V\mid W))$ by Jensen's inequality. This is the conditioned form of the Kilian--Nisan counting argument~\cite{ccx,bog}. Apply~\eqref{eq:contraction} and $H(Y_i\mid W)\le\rho d$ to obtain
\[
 1\ge kq^{-1-c\varepsilon}+q^{-\alpha-\varepsilon}
 \ge q^{-c\varepsilon}(k/q+q^{-\alpha}).
\]
The witness column makes the resulting gap strict even at $k=q$.

\subsection{Simultaneous construction}
When all modules are complete multipartite, take a prime power $t$ and assume $q=t^c>k$. Use the field $K=\F_q$, viewed over $\F_t$. For each edge $ij$ choose complementary coordinate projections $\pi_{ij},\pi_{ji}$ of ranks $|D_{ij}|,|D_{ji}|$, where $D_{ij}$ is the branch on the $j$ side of the cut. In each module label the parts by distinct nonzero $\lambda\in K$.
Take $S,Y_1,\ldots,Y_c$ independent uniform in $K$, and put
\[
 X_{i,\lambda}=
 \left(Y_i+\lambda S,\;(\pi_{ij}(\lambda Y_j))_{j\sim i}\right).
\]
Copy this share within its part. Witness $y_i$ receives $Y_i$. Witness edges and edges within a module recover by subtraction and division by a nonzero coefficient. Across $ij$, the ends with labels $\lambda,\mu$ recover the complementary projections of the \emph{same} element $\lambda\mu S$: multiply the other end's first entry before projecting, then subtract the projected mask. Thus every edge recovers.

If an independent set meets modules indexed by $I$, then $I$ is independent in $T$, at most one part is used per module, and $y_i$ is excluded for $i\in I$. Its joint view is a function of
$((Y_i+\lambda_i S)_{i\in I},(Y_j)_{j\notin I})$,
whose law given $S=s$ is the same for every $s$. This proves joint privacy even with repeated projections and copied shares. For each $i$ the branches $D_{ij}$ partition $V(T)\setminus\{i\}$. Given $S$, the entries of a module share are independent and uniform on the respective coordinate spaces, by independence of the masks and nonzero scalar multiplication; their law does not depend on $S$. Thus its entropy is $(c+\sum_{j\sim i}|D_{ij}|)\ln t=(2c-1)\ln t$, while witness entropy is $c\ln t$. This achieves $\alpha$. Arbitrarily large prime powers give the unrestricted optimum. Together with the lower bounds this proves the prime-power criterion and Corollary~\ref{cor:length}.

\subsection{Finite attainment at the cap}
Suppose finite laws with uniform $q$-point secrets tend to $\alpha$. The nonpower gap implies $q=t^c$. Let $M=t^{2c-1}$. Apply marginal trimming~\cite[Theorem~4.2]{forest} to a transversal through each module vertex $x$. The constants are fixed by $c,q,T$. It yields a set $A_x$ of labels with probability $1-o(1)$ and size tending to $M$, hence of size exactly $M$ eventually. For $c=1$ this is the singleton case of the same estimate. There are finitely many vertices, so these conclusions hold simultaneously.

Relabel each $A_x$ by $1,\ldots,M$ and collapse all other labels at $x$ to one extra symbol. Replace each witness share by a table giving, for each of its neighbors $x$ and each of the $M$ retained labels, the secret decoded from that pair at the original witness value. Fill unused decoder entries arbitrarily. These are local deterministic maps, so privacy persists and entropies do not increase. On the event that every module share is retained, all decoders are valid: original module labels are identified uniquely and witness edges use the tables. That event has probability $1-o(1)$, and the new alphabet of each share is uniformly finite.

Pass to a convergent subsequence on the resulting finite joint alphabet. Privacy persists by continuity. Every positive atom in the limit has retained labels in all modules. If two positive atoms violated recovery on the same edge, both would occur for sufficiently late members of the subsequence on the retained event, which is impossible. Entropy continuity on the finite alphabet gives the desired finite law at cap $\alpha$. The converse follows from the definition of the infimum.

\subsection{Rounding to an orthogonal array}
Use the $k$ representatives of a largest module and condition on $W=W_i$. For each representative $A$, every conditional atom given $W=w$ has mass at most $1/q$ by the private-pair atom bound~\cite[Theorem~1]{hcgu}; see also~\cite[Section~4]{forest} for its conditional form. Indeed, for a fixed value of $A$, the witness values over different secrets have disjoint supports, and each has at least the mass of that atom under the common conditional witness marginal. The conditional marginal of $A$ is the same under each secret by joint privacy of $(W,A)$. By~\eqref{eq:contraction}, some supported $w$ satisfies
\[
 \sum_{a=1}^k [H(A_a\mid W=w)-\ln q]\le kc\varepsilon\ln q .
\]
In coordinate $a$ retain atoms of mass strictly larger than $1/(q+1)$. Each retained alphabet has size at most $q$. The entropy defect is the expectation of $\ln(1/(q p))$, which is nonnegative on every atom and at least $\ln(1+1/q)$ on a discarded atom. A union bound, valid under each of the $q$ secrets, gives joint probability loss at most
\[
 \delta=\frac{kc\varepsilon\ln q}{\ln(1+1/q)} .
\]
If $\delta<1/(q+1)$, every retained alphabet has exactly $q$ labels: with at most $q-1$ it would miss mass at least $1/q$. Also each retained label appears under each secret after joint trimming, since each originally had mass $>1/(q+1)$. For any pair of different representative columns, their joint projection under each secret has at least $q$ pairs, and the $q$ secret-specific projections are disjoint by recovery. There are just $q^2$ pairs available. Thus each projection consists of exactly $q$ pairs and is a bijection. Fixing one representative as the address together with the secret now indexes $q^2$ rows; every pair of columns is orthogonal, including the secret column. If $k=1$ the required array always exists. This proves the explicit gap in Theorem~\ref{thm:classification}.

\paragraph{Composite sizes.}
For $c=1$, the exact criterion is the classical strength-two array with $k+2$ columns: one for $S$, one for $Y_1$, and one for each part. Indeed, each of these variables has entropy $\ln q$ at the cap. For a qualified pair $(U,V)$ of participants, privacy gives
$\ln q\le H(U\mid V)=\ln q+H(U\mid S,V)\le H(U)\le\ln q$.
The equality makes $U$ independent of $V$ and a function of $(S,V)$; at each $V$ it is uniform on $q$ labels by recovery. Thus $(S,U)$ parameterizes $q^2$ equiprobable rows, and all pairs of columns are orthogonal. Conversely, sampling the rows of such an array gives the ideal scheme~\cite{bd,bs}.

Suppose the necessary array exists and $q>k$. The array is a net of deficiency $D=q-k$. Bruck's completion theorem~\cite[Theorem~4.3 and Corollary]{bruck} completes this net to an affine plane of order $q$ whenever
$q>P(D-1)$, with $P(x)=x^4/2+x^3+x^2+3x/2$.
For example, fix odd $c\ge3$, take $q=21^c$ and $k=q-1$. The arithmetic and part-count conditions both hold. Nevertheless, such a plane would extend to a projective plane, contradicting Bruck--Ryser~\cite[Theorem~1]{br}: $q\equiv1\pmod4$ and is not a sum of two squares. The quantitative array gap applies. This does not characterize all composite sizes.

In the other direction, for fixed $k$ all sufficiently large orders $t$ have $k$ mutually orthogonal Latin squares by~\cite{ces}. Use the squares coordinatewise, replacing the field construction's first entry by $L_\lambda(S,Y_i)$ and its projected entries by $\pi_{ij}(Y_j)$, without multipliers. Each $L_\lambda$ is a Latin square and any two labeled outputs determine both arguments. Each projected input and the corresponding other endpoint's output therefore determine the secret coordinates on that projection. The privacy and entropy computations are unchanged. Thus for each fixed graph all sufficiently large $c$th powers are optimal supports, including composite ones.

There is also an exact all-base range: if $k\le2^c-1$, every integer $t\ge2$ gives an optimal size $t^c$. Factor $t$ into its maximal prime-power factors $u$, use the field construction separately for each $u^c\ge2^c>k$, and take the independent product. Each component keeps its recovery and privacy, and entropy is additive. The nonpower gap excludes the remaining sizes.

For a uniform source on $r=\prod_p p^{a_p}$ letters, let $g=\gcd_p a_p$, $\ell=c/\gcd(c,g)$ and $u=\min_p p^{a_p}$. The least optimal length lies between
$\ell\lceil\log_r(k+1)/\ell\rceil$ and $\ell\lceil\log_u(k+1)/\ell\rceil$.
Indeed $r^n$ is a $c$th power precisely at multiples of $\ell$, and each prime-power factor of $r^n$ exceeds $k$ if $u^n>k$. The product then attains the optimum. In particular all sufficiently large multiples of $\ell$ are optimal, while lengths outside these multiples are forbidden.

\section{Cost beyond the clique bound}\label{sec:cost}
Let $J_k$ be the four-vertex path $A-B-C-D$ with $B$ replaced by a clique of size $k\ge1$. Theorem~\ref{thm:classification} gives the unrestricted optimum $3/2$, also shared by the graph obtained by deleting all edges within that middle clique. The latter graph attains $3/2$ at $q=4$ for every $k$. The following result concerns the cost above the classical clique lower bound for $J_k$.

\begin{theorem}\label{thm:correction}
For every fixed integer $q\ge2$, $\sigma_q(J_k)=\log_q(k+1)+\Theta_q(1/k)$ as $k\to\infty$.
\end{theorem}

\begin{proof}
Write $B_1,\ldots,B_k$ for the middle clique in $J_k$. Use two independent share rows under distinct secrets, and let $p_V$ be their probability of agreeing on a private view $V$. Agreement events on the clique $A,B_1,\ldots,B_k$ are disjoint. The event that the rows agree on $C$ but not $A$ is disjoint from all of these by edges $CB_i$. Therefore
\[
 1\ge \sum_i p_{B_i}+p_A+p_C-p_{(A,C)}.
\]
Both $(A,C)$ and $(A,D)$ are private and $(C,D)$ recovers. The private-pair atom bound conditional on $A$ therefore caps every conditional atom of $C$ at $1/q$. This gives $p_{(A,C)}\le p_A/q$. Jensen's inequality and uniformization give $\sigma_q(J_k)\ge\log_q(k+2-1/q)$.

For the upper bound fix a prime $b\ge q$, and take the least $m\ge k+b$ with $m\equiv0\bmod b$ and $m\equiv1\bmod(q-1)!$. Such an $m$ exists by the Chinese remainder theorem. Let $R$ be uniform on $\Z/m\Z$, $H$ its subgroup of order $b$, $T(R)$ the coset of $R$, and $U$ independent uniform on $\Z/q\Z$. Represent $S$ by $0,\ldots,q-1$ and write $S'$ for the same value modulo $q$. Choose $k$ distinct slopes $\lambda_i$ outside $H$ and assign
\[
 X_A=T(R),\quad X_{B_i}=R+\lambda_i S,\quad
 X_C=(T(R),U+S'),\quad X_D=U .
\]
Every nonzero difference of two secrets is a unit modulo $m$ and maps $H$ onto itself. Thus two slope outputs determine the secret even if the difference of the slopes is not a unit. One slope and the coset determine the secret as well, since two candidate masks in one coset cannot differ by a unit times a slope outside $H$. The edge $CD$ recovers by subtraction. The maximal independent sets are $AC$, $AD$, and $B_iD$; in each case the conditional view has the same law under all secrets, by independence of the masks. The largest entropy is $\ln m$, since $H(T(R))=\ln(m/b)$ and $b\ge q$. In particular,
\[
 \log_q(k+2-1/q)\le\sigma_q(J_k)\le\log_q m,
 \qquad k+b\le m< k+b+b(q-1)!.
\]
The admissible values of $m$ are spaced by $b(q-1)!$, giving the bound on $m$ and the stated order. For $q=2$ one may take $b=2$ and $m=2\lceil(k+2)/2\rceil$ for every $k\ge1$.
\end{proof}

\section{Relation to prior work}\label{sec:prior}
The core and tree bounds are due to Csirmaz and Tardos~\cite{ct}. The ideal one-module case belongs to classical ideal graph schemes and threshold designs~\cite{bd,bs}. Multipartite coverings~\cite{bds} already give the unrestricted optimum on the complete multipartite modules over sufficiently large fields: orient the tree from each possible root in turn, and in each cover group a module's children and its witness into one extra part. A module appears in its own piece and in its parent's piece except when it is the root. Combining the $c$ covers gives load $2-1/c$, using a coordinate alphabet of size at least $k+1$. It does not establish the sharper condition $t^c>k$ at a coordinate alphabet of size $t$.

Combining these covers with the classical clique counting proof~\cite{ccx,bog} gives a coarse logarithmic separation at any prescribed $2-1/c$. The unbounded first size at load $3/2$ also follows from the one-leaf clique result of Gyarmati and Ligeti~\cite[Lemma~2.10]{gl}. For $c\ge2$, our results identify the sharp prime-power threshold for simultaneous substitutions, prove finite attainment at the optimum, and convert the nonexistence of a local array into a quantitative entropy gap. The completion and nonexistence results for designs are classical. Section~\ref{sec:cost} gives a graph-specific correction to the clique scale, and Example~\ref{ex:matched} illustrates fixed-size effects even when the clique number is held constant.

\section*{Use of AI tools}
AI tools (OpenAI ChatGPT and Codex) assisted with literature searches, proof search, mathematical derivations, implementation, formalization and drafting. The author directed the work and is responsible for the mathematical claims. The verification statement below specifies the scope of the formal proofs and computational checks.

\section*{Verification and data availability}
The companion Lean~4 development verifies Theorem~\ref{thm:classification}, Corollary~\ref{cor:length}, Example~\ref{ex:matched}, and the two-sided order in Theorem~\ref{thm:correction}. It constructs the finite field scheme, checks finite attainment from the fixed-size infimum, and proves the entropy-to-array implication. The classical design existence and nonexistence theorems remain external; the applications of a given family of Latin squares or a missing array are checked. The accompanying Python programs check selected constructions without external data. The enumerations are not premises of the proofs.

\begingroup\raggedright

\endgroup
\end{document}